\documentclass[aps,prl,10pt,twocolumn,superscriptaddress,longbibliography]{revtex4-2}
\usepackage{graphicx,booktabs,adjustbox,tabularx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,microtype}
\definecolor{apsblue}{RGB}{24,58,108}
\usepackage[colorlinks=true,linkcolor=apsblue,citecolor=apsblue,urlcolor=apsblue]{hyperref}
\newtheorem{theorem}{Theorem}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Ein}{Ein}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Div}{div}
\DeclareMathOperator{\grad}{grad}
\newcommand{\Lie}{\mathcal L}
\newcommand{\fast}{\mathsf D}
\hypersetup{pdftitle={Local and Global Vacuum Realization of Smooth Massless Einstein-Vlasov Metrics},pdfauthor={Jiaxu Wen}}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother
\title{Local and Global Vacuum Realization of Smooth Massless Einstein--Vlasov Metrics}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}
\date{Zenodo v1.4.0, 2 January 2027}
\begin{abstract}
Can vacuum gravitational waves reproduce the geometry sourced by collisionless massless particles moving in a continuum of directions, first near an interior event and then throughout an entire regular evolution? We establish both an independent local realization and a global theorem on the whole manifold, without symmetry or smallness of the target. Locally, near any interior event with a smooth finite initial radial intensity, a self-contained deterministic multiphase geometric-optics construction with co-moving phase displacements yields exact vacuum metrics on one harmonic neighborhood converging in \(C^0\), with first derivatives bounded in \(L^4\) and weakly convergent in \(L^2_{\rm loc}\), reproducing the full Vlasov stress. Globally, for any smooth globally hyperbolic massless Einstein--Vlasov spacetime with smooth finite third radial moment on a Cauchy surface---allowing noncompact or nonorientable slices, gas extending to every spatial end, and projected caustics---we construct a single sequence of maximal globally hyperbolic vacuum developments diffeomorphic to the entire manifold. The pulled-back metrics converge in \(C^0_{\rm loc}\), their first derivatives converge weakly in every finite \(L^p_{\rm loc}\) (\(1\le p<\infty\)), and every quadratic derivative product converges weakly to a smooth six-index tensor whose contraction equals the Vlasov stress, while remaining distinct from uniform pointwise derivative bounds. The global construction builds on the closed-slice finite-time vacuum wave theorem of OpenAI \emph{Vacuum gravitational collapse III} via thin exact vacuum collars, auxiliary-stress closure, onto maximal embeddings preserving a fixed observation frame, and observer-energy control of local moments. In the conformal subclass with compact gas, an exact static Schwarzschild exterior, and regular future and past conformal ends as in \emph{Vacuum gravitational collapse I}, every approximant can be chosen timelike, null, and spacelike geodesically complete, including nonzero small-data solutions with anisotropic pressure.
\end{abstract}
\maketitle
\setcounter{secnumdepth}{2}

\section{The inverse problem from one neighborhood to the whole manifold}\label{sec:intro}

A ripple of amplitude proportional to its wavelength disappears from the spacetime metric in the short-wave limit, yet its first derivatives carry finite energy. For one family of gravitational waves the averaged stress travels along null rays~\cite{Isaacson1,Isaacson2}. For a collisionless gas of massless particles, however, a continuum of directions can carry different intensities at the same event. Can pure vacuum gravity reproduce the full curvature of that gas---including its momentum flux and anisotropic stresses---locally around any interior event, and globally by a single sequence across an entire regular spacetime?

Burnett posed this converse to the high-frequency limit problem in Ref.~\cite{Burnett} (Sec.~II, Eqs.~(10)--(12), (17), and p.~94). Huneau and Luk stated it as Conjecture~1.2 of Ref.~\cite{Survey} (and formulated its global and completeness facets in Problems~8.2, 8.5, and 8.8, pp.~27--28 of arXiv:2404.07659v1). Forward theorems such as Theorem~1.5 of Ref.~\cite{Forward} start from exact vacuum metrics obeying prescribed derivative and gauge bounds; the inverse problem requires constructing exact vacuum metrics starting only from the target Einstein--Vlasov geometry.

Earlier inverse constructions imposed special structure or finite angular resolution. Luk and Rodnianski realized two distinguished null directions in a characteristic setting~\cite{Double}. Without symmetry, Touati developed geometric optics for one and then finitely many null dusts~\cite{One,Many}; in the weak formulation of Eqs.~(1.2)--(1.4) of Ref.~\cite{Many}, Theorem~1.3 supplies small-data realizations whose estimates depend on the number of streams (Ref.~\cite{Many}, p.~37 of arXiv:2402.17530v2). Under \(U(1)\) symmetry, Huneau and Luk introduced angular frequency rescaling and passed from finitely many dusts to a continuous distribution for a small-data class~\cite{Polar,Dust}. In Version~1.3.0 of this work~\cite{Wen130} (preserved below as Theorem~\ref{result} and Secs.~\ref{sec:scales}--\ref{sec:local_limit}), we removed symmetry and smallness locally on one neighborhood of an interior event. Independently, OpenAI \emph{Vacuum gravitational collapse III}~\cite{CollapseIII} (Theorem~A, pp.~1--2) established an entire prescribed regular finite slab with closed oriented slices and convergence through projected caustics.

Here we pass from one neighborhood to a single vacuum sequence on the whole manifold, and place the local and global theorems side by side to distinguish their hypotheses, topologies, and methods.

We use signature \((-+++)\), geometric units (\(G=c=1\)), and zero cosmological constant. Let \(f\ge0\) be a distribution on the punctured future null cotangent cone, transported along the null geodesic flow~\cite{Kinetic}. Because the massless stress tensor is trace free, the Einstein--Vlasov equation reduces to
\begin{equation}
 \begin{gathered}\Ric(g)_{ab}=\Ein(g)_{ab}=S_{ab}=8\pi T_{ab},\\
 T_{ab}=\int p_a p_b f\,d\mu_{g,x}(p),
 \end{gathered}\label{stress}
\end{equation}
where \(d\mu_{g,x}(p)=d^3p_i/(\sqrt{|\det g|}\,p^0)\) in spatial covector coordinates (equivalently \(d^3p/|p|\) in a local orthonormal frame). On a smooth spacelike hypersurface or disk, write \(p_i=r\omega_i\) with \(\omega\in S^2\) and fix the normal covector component by the future null condition. The \emph{initial radial intensity} (or third radial moment) condition requires that
\begin{equation}
 I(x,\omega)=\int_0^\infty r^3 f(x,r\omega)\,dr
 \label{intensity}
\end{equation}
be finite and smooth in position and direction, with arbitrary zeros permitted. Changing between Euclidean spatial covector spheres and metric unit spheres rescales \(r\) by a smooth positive factor and leaves smoothness and finiteness of Eq.~\eqref{intensity} invariant; local support in a compact momentum annulus suffices.

\begin{theorem}[Local vacuum realization]\label{result}
Let \((g,f)\) be a smooth massless Einstein--Vlasov solution in \(3+1\) dimensions. At any interior event \(x_0\) with the intensity condition~\eqref{intensity} on a spacelike disk through \(x_0\), there exist a relatively compact open coordinate neighborhood \(U\ni x_0\) and smooth Lorentzian metrics \(g_j\) on \(U\) such that
\begin{equation}
 \begin{gathered}
 \Ric(g_j)=0,\qquad \|g_j-g\|_{C^0(U)}\longrightarrow0,\\
 \sup_j\|\partial g_j\|_{L^4(U)}<\infty,\quad
 \partial g_j\rightharpoonup\partial g\ \text{in } L^2_{\rm loc}(U).
 \end{gathered}\label{limits}
\end{equation}
The effective source in the Ricci equation is \(8\pi T_{ab}\) of Eq.~\eqref{stress}.
\end{theorem}

Theorem~\ref{result} requires no global hyperbolicity, symmetry, or smallness: \(U\) extends to both sides of the disk in one chart harmonic for \(g\), and the approximants obey generalized wave coordinate conditions in that chart. However, both \(U\) and the sequence \((g_j)\) may depend on \(x_0\), and the construction avoids projected caustics by shrinking the neighborhood.

For the global theorem, let \((M,g,f)\) be a smooth globally hyperbolic massless Einstein--Vlasov spacetime with Eq.~\eqref{intensity} satisfied on a smooth spacelike Cauchy surface. Fix an orthogonal Cauchy splitting \(M=\mathbb R\times\Sigma\), \(g=-\alpha^2dt^2+\gamma_t\), with future unit normal \(\nu\)~\cite{BS} (Theorem~1.2). As constructed in Sec.~\ref{sec:global}, let \(dM_x(\zeta)\) be the transported scalar measure on the two null sheets, even under reversal \(\zeta\mapsto-\zeta\), satisfying \(\int\zeta_m\zeta_n\,dM_x(\zeta)=S_{mn}\). For the unit spatial direction \(\ell\) of \(\zeta\) relative to \(\nu\), define the screen projector and its trace-free symmetric tensor projector
\begin{equation}
 \begin{aligned}
 P_{ab}&=g_{ab}+\nu_a\nu_b-\ell_a\ell_b,\\
 \Pi_{ab,cd}&=\tfrac12(P_{ac}P_{bd}+P_{ad}P_{bc}-P_{ab}P_{cd}).
 \end{aligned}
 \label{projectors}
\end{equation}

\begin{theorem}[Global vacuum realization on the whole manifold]\label{global_result}
Let \((M,g,f)\) be a smooth globally hyperbolic massless Einstein--Vlasov solution in \(3+1\) dimensions satisfying Eq.~\eqref{intensity} on a smooth spacelike Cauchy surface. There exist smooth maximal globally hyperbolic vacuum developments \((V_j,\widehat g_j)\) and diffeomorphisms \(\Phi_j:M\to V_j\) onto them such that, for \(g_j=\Phi_j^*\widehat g_j\), \(u_j=g_j-g\), and any fixed smooth connection \(\nabla\),
\begin{equation}
 \begin{aligned}
 \Ric(g_j)&=0\quad\text{on }M,\qquad u_j\longrightarrow0\quad\text{in }C^0_{\rm loc}(M),\\
 \nabla u_j&\rightharpoonup 0\quad\text{in }L^p_{\rm loc}(M)\quad(1\le p<\infty),\\
 \nabla_m u_{j,ab}\nabla_n u_{j,cd}&\rightharpoonup \mu_{mnabcd}=2\!\int\zeta_m\zeta_n\Pi_{ab,cd}\,dM_x(\zeta).
 \end{aligned}
 \label{global_limits}
\end{equation}
The last convergence holds against compactly supported smooth tensor densities, the limit \(\mu_{mnabcd}\) is smooth in the fixed splitting~\eqref{projectors}, and
\begin{equation}
 \tfrac14 g^{ac}g^{bd}\mu_{mnabcd}=S_{mn}.
 \label{trace_id}
\end{equation}
\end{theorem}

Theorem~\ref{global_result} imposes no restriction on data size, angular support, duration of regular evolution, orientability, or spatial compactness: the gas may extend to every spatial end, and null rays may develop projected caustics. Restriction preserves Eq.~\eqref{global_limits} on any open subset of a globally hyperbolic solution, and local \(C^{12}\) regularity of \(I\) suffices for the convergence statements with the corresponding regularity of \(\mu\) (Supplement, Part~II, Sec.~G6.1).

A global diffeomorphism onto a maximal development cannot extend a finite affine lifetime: outside the observed compact region, the marking need not preserve a prescribed clock. Controlling the global ends of the vacuum developments themselves yields geodesic completeness in a conformal subclass.

\begin{theorem}[Geodesically complete vacuum approximants]\label{complete_result}
Assume in addition to Theorem~\ref{global_result} that a Cauchy surface \(\Gamma\simeq\mathbb R^3\) carries spatially compact gas, has an exact static Schwarzschild exterior, and admits regular conformal ends in both the future and the past in the sense of Ref.~\cite{CollapseI} (Secs.~Zc3.1, Zc3.3; Supplement, Part~II, Sec.~GE.1). For the orthogonal splitting already fixed in Eq.~\eqref{projectors}---independently of \(\Gamma\)---the sequence in Theorem~\ref{global_result} can be chosen so that every \(g_j\) is timelike, null, and spacelike geodesically complete in both directions. These hypotheses hold for all sufficiently small smooth constrained data near Minkowski space with fixed gas support, exterior Schwarzschild matching radius, and momentum annulus, including explicit nonzero solutions with anisotropic pressure.
\end{theorem}

\paragraph{Distinct methods and scope.}
Theorems~\ref{result} and \ref{global_result} are proved by fundamentally different mechanisms. Theorem~\ref{result} (Secs.~\ref{sec:scales}--\ref{sec:local_limit}, Appendices~\ref{modes}--\ref{gain}, and Supplement, Part~I, Secs.~1--9) is completely self-contained and deterministic: it approximates the gas by \(N\) self-consistent null-dust streams on a common lifespan via a wavefront Bochner estimate for shear, separates mixed modes by exponentially spaced frequencies \(c_A=R^A\), corrects oscillatory vacuum data on one small ball via fourth-moment pairing, and removes single-ray refraction by co-moving both the metric and its coordinate source along mollified phase shifts \(\theta_A=v_A/\lambda+\lambda\psi_A\). Because it relies on single-valued real eikonal phases, it works locally near any interior event without requiring global hyperbolicity, but cannot pass through projected caustics.

Theorem~\ref{global_result} (Sec.~\ref{sec:global} and Supplement, Part~II, Secs.~G1--G7) replaces real optical graphs by phase-space transport of the polarization measure \(dF_x=\frac12\Pi\,dM_x\), bypassing caustics. Starting from the closed-slice finite-time vacuum wave theorem of OpenAI \emph{Vacuum gravitational collapse III}~\cite{CollapseIII} (Theorem~A, Theorems~32.1, 32.4, and Propositions~35.1, 35.4, 36.2), it overcomes three global obstructions: (i) opening thin exact vacuum collars via support-preserving constraint recovery~\cite{IMOT} to separate arbitrary noncompact ends without altering a protected causal past; (ii) closing the slab with an auxiliary conserved stress separated from the observation region and embedding the resulting vacuum domain into the maximal development of the whole slice via a single onto marking \(\Phi_h\) agreeing with the original coordinates on the observed compact set; and (iii) controlling all local derivative moments across growing observation regions by the fixed observer's physical energy \(4S(\nu,\nu)\) rather than stage-dependent slab constants. Theorem~\ref{complete_result} (Sec.~\ref{sec:complete} and Supplement, Part~II, Sec.~GE) combines this with a plateau deformation preserving the fixed observer splitting and three coupled evolutions sharing one physical preparation and Gaussian input, importing the regular conformal end geometry of \emph{Vacuum gravitational collapse I}~\cite{CollapseI}.

\paragraph{Finite local \(L^p\) versus pointwise bounds.}
Neither construction claims the full pointwise Burnett converse. In Theorem~\ref{global_result}, assigning \(g(0)=g\) and \(g(\lambda)=g_j\) for \(1/(j+1)<\lambda\le 1/j\) realizes Burnett's conditions (i), (ii), and (iv) of Ref.~\cite{Burnett} (Sec.~II, Eqs.~(10)--(12)) on one manifold (Supplement, Part~II, Sec.~G5.3). However, uniform bounds in every finite \(L^p_{\rm loc}\) (\(1\le p<\infty\)) are strictly weaker than the pointwise derivative bound of Burnett's condition (iii) or the single-scale pointwise hierarchy of Eq.~(1.3) in Ref.~\cite{Survey}. Indeed, for the Gaussian-moment selection in Sec.~\ref{sec:global}, wherever a derivative row has limiting variance at least \(c>0\) on a box, its \(2m\)-th sliding line average forces \(\liminf_{j\to\infty}\|\nabla u_j\|_{L^\infty}\ge\sqrt{c}\,((2m-1)!!)^{1/(2m)}\) for every integer \(m\ge1\), which diverges as \(m\to\infty\). Likewise, Theorem~\ref{result} yields uniform local \(L^4\) control with widely separated ray frequencies rather than single-scale pointwise bounds. Both the pointwise converse and geodesic completeness under general decay assumptions alone remain open.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{assets/Figure_1.pdf}
\caption{\textbf{Two obstacles to a common local neighborhood (Theorem~\ref{result}).} (a) In a local orthonormal frame write \(k_A=\kappa_A(-1,\boldsymbol n_A)\) with \(|\boldsymbol n_A|=1\). The mixed symbol has magnitude \(\kappa_A\kappa_B d^2\), where \(d\) is the chord length. (b) Even one wave has a resonant response. The solid curve gives the spatial derivative at \(x^1=0\) of the exact flat-space particular solution in Eq.~\eqref{flat}; dashed lines give its envelope. (c) Schematic spatial diameter of a common two-sided domain. For a coordinate speed bound \(c_*\), data on the orange segment determine the homogeneous gauge field inside the dashed lines. The same interior box \(U\) works at all resolutions.}
\label{geometry}
\end{figure*}

\section{Two scales and a local time interval}\label{sec:scales}

We first present the independent local construction proving Theorem~\ref{result} (detailed in Supplement, Part~I, Secs.~1--9). In the local sections~\ref{sec:scales}--\ref{sec:local_limit} and Appendices~\ref{modes}--\ref{gain}, \(n\) denotes the future unit normal to the initial slice \(t=0\).

First approximate the gas by \(N\) null streams, each transported on the metric they source together. Then realize each such metric \(b=b_N\) by vacuum waves, with a wavelength parameter \(\lambda\). A nearly parallel pair can give a small divisor in the mixed harmonics [Fig.~\ref{geometry}(a)]. The full quadratic Ricci numerator can stay nonzero as the directions coalesce: two identical perturbations quadruple the self term rather than doubling it. We can afford large constants \(C_N\) at the second step if they multiply errors that vanish as \(\lambda\to0\) at fixed \(N\). An existence condition \(C_N T<1\) would lose the time interval.

Even one direction presents a problem: refraction. Let \(v\) be a null phase, \(L=(dv)^{\sharp_b}\), and write a trial metric as \(m=b+\lambda a(x,v/\lambda)+\cdots\). Add \(\lambda^2w\). In the reduced wave equation, the inverse-metric variation against the second derivatives of \(m\), divided by \(\lambda^2\), contains
\begin{equation}
 -\lambda^{-1}w(L,L)a'' ,\label{singular}
\end{equation}
where primes denote angle derivatives. Even constant \(w\) gives resonant forcing. For \(v=x^1-t\) in flat space,
\begin{equation}
 z=t\sin(v/\lambda),\qquad \Box z=2\lambda^{-1}\cos(v/\lambda).
 \label{flat}
\end{equation}
Thus \(\partial_1 z\) grows in amplitude like \(|t|/\lambda\) [Fig.~\ref{geometry}(b)]. We let the slow part of \(w\) move the phase of the whole profile. The crucial estimate will concern the square of the gradient of this displacement.

\section{From particles to self-consistent rays}\label{sec:rays}

For each initial direction solve \(|du|_g^2=0\), \(u|_{t=0}=x\cdot\omega\), choosing the gradient \(L=(du)^{\sharp_g}\) future directed. Initially \(p=r\,du\). Put
\begin{align}
 \rho_0(x,\omega)&=\frac{8\pi}{\sqrt{|\det g|}\,L^0}
 \int_0^\infty r^3 f(0,x,r\,du)\,dr,\notag\\
 \Div_g(\rho L)&=0,\qquad
 8\pi T=\int_{S^2}\rho\,du\otimes du\,d\omega .\label{rays}
\end{align}
To see the stress identity, evolve with the coordinate-time Hamiltonian \(-p_0\). It preserves \(d^3x\,d^3p_i\). Its homogeneity keeps trajectories independent of the initial radius and carries the initial graph to \(r\,du\) before caustics. In the stress integral \(p_a p_b/p^0=r u_a u_b/L^0\); the remaining density is exactly the transported \(\sqrt{|\det g|}L^0\rho\). The label in the integral is the \emph{initial} direction.

Take positive area weights \(q_A\) for distinct representatives \(\omega_A\) of cells of vanishing mesh. Add a positive constant \(\eta_N\to0\) to the sampled initial intensities. This permits smooth square roots even when the limiting intensity has zeros. The stress projections converge smoothly, so a local conformal correction gives converging constrained data~\cite{BI} (Appendix~\ref{data}).

\paragraph{Why the lifespan is uniform.}
Let \(H^\alpha(b)=b^{ij}\Gamma^\alpha_{ij}(b)\), with spacetime indices in the contraction. Solve the wave equation iteratively,
\begin{equation}
 \Ric(b)-\tfrac12\Lie_{H(b)}b=B,
 \quad B=\sum_A q_A\rho_A\,du_A^{\otimes2},\label{reduced}
\end{equation}
using the preceding streams on the right. Compute the new optical functions and transport the densities on the new metric. Direct density transport costs two derivatives of \(u\) through \(\chi=\Box_b u\). Instead, let \(S\) be the wavefront \(t,u=\mathrm{const}\), \(\Theta=(\nabla^2_b u)|_{TS}\), and \(L=(du)^{\sharp_b}\). The null expansion equation~\cite{Sachs,Ell} gives
\begin{align}
 Y&=\chi+H(b)^\alpha u_\alpha,\qquad \chi=\tr_S\Theta,\notag\\
 LY&=-|\Theta|^2-B(L,L).\label{expansion}
\end{align}
Here \(L\chi=-|\Theta|^2-\Ric(b)(L,L)\) and \(\nabla_L L=0\), so \((\Lie_H b)(L,L)/2=L[b(H,L)]\). This removes a derivative of the gauge field even on iterates that violate the constraints.

The trace alone does not specify both shear components. A surface elliptic estimate recovers them at the top spatial order. The integrated Bochner identity on wavefront patches bounds the projected spatial Hessian by its trace and first derivatives in \(L^2\). After \(s\) spatial differentiations, a derivative on the projection leaves at most \(s+1\) derivatives of \(u\). Thus \(\|\Theta\|_{H^s}\) is controlled by the norms of \(b,\partial b,d_xu,Y\) at order \(s\). The equations for the first derivatives of \(u\) involve at most one derivative of \(b\). Thus the wave and transport energies close for \(s\ge7\), taking a maximum over directions in the transport equations and using \(\sum q_A=4\pi\) in the wave source. The difference estimate one order lower gives convergence by the quadrature error on the smooth reference solution (Supplement, Part~I, Secs.~2--4).

The constraints propagate, giving exact stream metrics \(b_N\to g\) smoothly in a common box. The map from \(\omega\) to the normalized spatial phase gradient is the identity plus \(O(|t|)\) in \(C^1(S^2)\) by the differentiated characteristic equations. This keeps the directions distinct on one interval even as the minimum initial separation tends to zero.

\section{Polarization, interference and initial data}\label{sec:pol}

Fix \(N\). Rescale \(v_A=c_Au_A\), and henceforth in Secs.~\ref{sec:pol}--\ref{sec:local_limit} put \(k_A=dv_A\), \(L_A=k_A^{\sharp_b}\). Following Refs.~\cite{Polar,Dust}, we may assign a different frequency to each direction. Take \(c_A=R^A\) for sufficiently large \(R\) at this resolution. For each integer combination \(k_\nu=\sum_A\nu_A k_A\) with \(0<|\nu|_1\le4\) the largest index dominates the spatial gradient. For a mixed mode the largest two distinct indices give the unique highest power of \(R\) in \(b^{-1}(k_\nu,k_\nu)\); their inner product before rescaling is bounded away from zero on the compact box. Hence all these mixed modes are noncharacteristic.

Use independent periodic angles \(\theta_A\) with derivative \(\fast_i=\partial_i+\lambda^{-1}\sum_A k_{Ai}\partial_{\theta_A}\). We construct
\begin{align}
 m&=b+\lambda a+\lambda^2p+\lambda^3 c,\quad a=\sum_A D_A\cos\theta_A,\notag\\
 \Ric_{\fast}(m)&=\lambda^2 R_m(x,\theta,\lambda),\label{profile}
\end{align}
with smooth bounded residual coefficient at fixed \(N\). Choose \(D_A\) initially a trace-free tensor on the two-plane transverse to the ray in the initial disk. Transport in a parallel frame by
\begin{equation}
 (2\nabla_{L_A}+\Box_b v_A)D_A=0,\quad
 |D_A|_b^2=8q_A\rho_A/c_A^2 .\label{power}
\end{equation}
The second relation persists because both sides have the same expansion law. The factors \(c_A\) cancel in the coordinate amplitudes: \(\sum_A|k_A\otimes D_A|^2_{\rm coord}\le C\) independently of \(N\).

Freeze the slow variables for a single phase. For a transverse metric \(I+\lambda D\cos\theta\) the order-zero Ricci term is
\begin{equation}
 |D|_b^2\big(-\tfrac12\cos^2\theta+\tfrac14\sin^2\theta\big)k\otimes k.
 \label{mean}
\end{equation}
Its mean is \(-|D|_b^2 k\otimes k/8\). Summed over rays, it cancels \(\Ric(b)\) in every component. The oscillatory coefficients require more than averaging. Appendix~\ref{modes} uses the contracted Bianchi identity at the first unsolved order to characterize exactly which modes can be canceled algebraically. Two transverse transport equations supply the rest. The contracted connection of the resulting profile satisfies
\begin{equation}
 h=H_{\fast}(m)=H(b)+O_N(\lambda),\qquad
 \partial_{\theta_A}h=O_N(\lambda).\label{h}
\end{equation}

\paragraph{A radius independent of the number of waves.}
The unshifted profile at \(\theta=v/\lambda\) induces data \((\gamma,K)\) with vacuum constraint error \(O_N(\lambda^2)\). For \(D=d_x\), the leading oscillations of \(D\gamma,K\) have square-summable amplitudes by Eq.~\eqref{power}. In their fourth powers, every nonconstant phase has nonzero spatial gradient. Integration at fixed \(N\) leaves only index pairings~\cite{Dust}. Consequently
\begin{equation}
 \limsup_{\lambda\downarrow0}\int_{B_r}(|D\gamma|^4+|K|^4)\,dx\le C|B_r|,
 \label{four}
\end{equation}
with \(C\) independent of \(N,r\). This gives small \(L^3\) norms on one ball. A weak coercivity estimate there, followed by regularity at scale \(\lambda\), corrects the full oscillatory data to exact vacuum data (Appendix~\ref{data}).

\section{Moving the wave and its coordinate source}\label{sec:shift}

For spatial convolution \(J_\lambda\) by a smooth unit-mass mollifier of radius \(\lambda\), set
\begin{align}
 \theta_A&=v_A/\lambda+\lambda\psi_A,\qquad G=m^\psi+\lambda^2 w,\notag\\
 2L_A\psi_A&=J_\lambda W_A,\quad W_A=w(L_A,L_A),\quad \psi_A|_0=0.
 \label{shift}
\end{align}
Here a superscript \(\psi\) denotes evaluation at these angles. Solve the reduced equation
\begin{equation}
 -2\Ric(G)+\Lie_{H(G)-h^\psi}G=0 .\label{wave}
\end{equation}
We compute \(h\) in Eq.~\eqref{h} \emph{before} inserting the displacement. Subtract the same operator on \(m,h\) with \(\fast\) derivatives, evaluated at the same shifted angles, and divide by \(\lambda^2\). For example,
\begin{equation}
 \partial_i h^\psi-(\fast_i h)^\psi
 =\lambda\sum_A(\partial_{\theta_A}h)^\psi\partial_i\psi_A .
 \label{gmove}
\end{equation}
By Eq.~\eqref{h} the coefficients on the right are \(O_N(\lambda^2)\). The same holds for the metric, with the additional term \(\lambda^2\partial_i w\). The only inverse wavelength left in the wave equation is
\begin{equation}
 \sum_A\frac{a_A''}{\lambda}(2L_A\psi_A-W_A)
 =-\sum_A a_A''\frac{(1-J_\lambda)W_A}{\lambda},\label{cancel}
\end{equation}
where \(a_A''=-D_A\cos\theta_A\). The right side costs one spatial derivative of \(W_A\). This uses the frequency separation in Refs.~\cite{One,Many} as an equation for the displacement of the whole profile.

\paragraph{Recovering a derivative.}
Write \(G^{ij}\partial_{ij}w=Z\) and \(Q=\Box_b\), acting componentwise. The second derivatives of a displacement enter only through \(G^{ij}\partial_{ij}\psi_A\). The difference of inverse metrics \(G^{-1}-b^{-1}=O_N(\lambda)\) pays for one derivative of the mollifier. For \(Q\psi_A\), commute \(Q\) with the normalized transport \(X=L/L^0\). Because \(\nabla^2_b v\) annihilates \(L\), the principal commutator contains only pairs of wavefront derivatives or a derivative along the ray. The latter is controlled by Eq.~\eqref{shift}; the former are estimated from their trace by the same surface estimate used for the shear. The wave operator on the smoothed source then costs only \(\|Z\|_2\) and first derivatives of \(w\) (Appendix~\ref{gain}).

\paragraph{A small nonlinear cost.}
Use slice norms \(|z|_s=\sum_{j=0}^s\lambda^j\|D^j z\|_2\) and set
\begin{align}
 E={}&1+\|w\|_2+|\partial w|_s\notag\\
 &+\sum_A\big(\|\psi_A\|_2+|D\psi_A|_{s+1}+|Q\psi_A|_s\big).
 \label{energy}
\end{align}
The leading profile is a sum of single-angle terms. Thus the only products of displacement gradients with just one factor of \(\lambda\) are diagonal and have the null contraction
\begin{equation}
 \lambda b^{-1}(d\psi,d\psi)=
 \lambda\big[-2(L\psi)(\underline L\psi)+|\nabla_S\psi|^2\big],
 \label{null}
\end{equation}
where \(\underline L\) is the conjugate null normal to \(S\) with \(b(L,\underline L)=-1\). The transport controls the first product. One unscaled tangential derivative gives \(L^8\) control on two-dimensional wavefront patches. Restriction to area \(O_N(\lambda^2)\) gains \(\lambda^{3/4}\) in \(L^2\). After the three-dimensional multiplier cost \(\lambda^{-3/2}\), the prefactor \(\lambda\) still leaves a gain of \(\lambda^{1/4}\). This yields
\begin{align}
 |Z|_s&\le C_N(E+\lambda^{1/4}E^2),\notag\\
 E(t)&\le C_N+C_N\int_0^t E(r)\,dr\qquad(t\ge0)\label{bound}
\end{align}
under \(\lambda^{1/4}E\le\delta_N\), with the reflected estimate for negative time. All other quadratic gradient products carry at least \(\lambda^2\), giving \(\lambda^{1/2}\) even with the full multiplier cost.

\paragraph{Starting and continuing the evolution.}
The corrected spatial metric sets \(w(0)\) once the lapse and shift are fixed. It determines \(\partial_t\psi_A(0)\) through Eq.~\eqref{shift}. The corrected second fundamental form and the four gauge conditions then set \(\partial_t G(0)\). In recovering \(\partial_t w(0)\) we subtract the phase-velocity contribution, just as in Eq.~\eqref{gmove}. The bound in Appendix~\ref{data} gives \(E(0)\le C_N\); the initial \(Q\psi_A\) uses only one derivative of the smoothed source.

At fixed \(\lambda>0\) the transports are smoothing in \(w\), and their time derivatives involve at most \(\partial_t w\) in the wave equation. Local wave evolution~\cite{HKM} and transport therefore start the solution. Their energy estimates give the second line of Eq.~\eqref{bound}: the source \(Z\) enters the estimate for \(Q\psi_A\) under a time integral. Supplement, Part~I, Secs.~7--8, details the subtraction and the differentiated bounds. Choosing \(\lambda^{1/4} C_N e^{C_N T}<\delta_N/2\) improves the assumed bound. The metric remains hyperbolic and the continuation norms remain finite through the prescribed slab.

\section{The local vacuum limit}\label{sec:local_limit}

The discrepancy \(H(G)-h^\psi\) vanishes initially. The constraints give zero normal derivatives as well (Appendix~\ref{data}). Its homogeneous wave equation therefore makes \(G\) vacuum on the interior domain in Fig.~\ref{geometry}(c), even though we selected the coordinate source by spatial convolution. For a ball of radius \(r_0\) inside the reduced evolution and a common speed bound \(c_*\), take
\begin{equation}
 U=(-T_0,T_0)\times B_a,\quad a+c_*T_0<r_0,\quad T_0<T.
\end{equation}
These choices precede the diagonal selection.

At each resolution the estimates yield \(G-b_N=O_N(\lambda)\) uniformly and
\begin{equation}
 \partial G=\partial b_N-\sum_A k_A\otimes D_A\sin(v_A/\lambda)+o_N(1)
 \label{final}
\end{equation}
in sup norm as \(\lambda\downarrow0\). Indeed \(\lambda\psi_A\) and \(\lambda^2\partial(w,\psi)\) are \(O_N(\lambda^{1/2})\) by scaled Sobolev embedding. Applying the pairing argument of Eq.~\eqref{four} on \(U\) bounds the limiting fourth moment independently of \(N\). Choose one \(\lambda_N<1/N\) at each resolution so that both approximation errors are below \(1/N\) and the fourth moment stays within one unit of its uniform bound. Uniform convergence identifies the distributional derivatives; boundedness gives the weak convergence in Eq.~\eqref{limits}. The averaged term in Eq.~\eqref{mean} tends to \(-8\pi T\) by Eq.~\eqref{rays} and smooth convergence of the stream metrics, completing the proof of Theorem~\ref{result} (Supplement, Part~I, Sec.~9).

\begin{figure*}[t]
\centering
\IfFileExists{assets/Result.pdf}{\includegraphics[width=\linewidth]{assets/Result.pdf}}{}
\caption{\textbf{From one local chart to a global vacuum marking (Theorems~\ref{result} and \ref{global_result}).} Comparison of the local neighborhood construction in Secs.~\ref{sec:scales}--\ref{sec:local_limit} with the global stage-\(j\) construction in Sec.~\ref{sec:global}. Nested observed compact sets \(K_*\subset K^+\) determine a compact protected causal past \(\mathcal P=J_g^-(K^+)\cap\{t\ge a\}\) (shaded) reaching the preparation slice \(\{t=a\}\). A thin exact vacuum collar around the central domain \(D\) separates the unaltered interior from independent vacuum preparations on outer pieces of noncompact \(\Sigma\). While the local construction yields event-dependent harmonic charts \(U\ni x_0\) before caustics, the global marking \(\Phi_j:M\to V_j\) embeds the observed vacuum past into the maximal globally hyperbolic vacuum development of the entire slice \(\Sigma\), preserving the original observation coordinates on \(K_*\) and extending globally along a complete timelike flow.}
\label{global_fig}
\end{figure*}

\section{Global vacuum realization on the whole manifold}\label{sec:global}

To pass from one local neighborhood (Theorem~\ref{result}) to a single sequence on the entire globally hyperbolic manifold \(M\) (Theorem~\ref{global_result}), we must overcome projected caustics, noncompact or nonorientable spatial ends, growing stage-dependent constants, and incompatibilities between separate local vacuum developments. Full proofs appear in Supplement, Part~II, Secs.~G1--G7.

\paragraph{Phase-space transport and the caustic obstruction.}
Smooth single-valued real optical phases cannot in general cover a global spacetime. Indeed, in the static radiation spacetime
\begin{equation}
 \begin{gathered}g=-r\,dt^2+\tfrac74\,dr^2+r^2d\omega_{S^2}^2,\\
 8\pi\rho=\frac{3}{7r^2},\quad P_r=P_\theta=P_\phi=\frac{\rho}{3},
 \end{gathered}\label{caustic_metric}
\end{equation}
on \(|t|<\sqrt{7r}\) (realized by a smooth energy bump \(f=F(-p_t)\)), positive tangential pressure forces at least one ninth of the energy at \(t=0,r=1/7\) onto rays sweeping through spherical angle \(\Delta\varphi>\pi\) on \(|t|\le 3/4\) (Supplement, Part~II, Sec.~G7). Rotating such a geodesic produces a screen Jacobi variation of strictly negative index that persists for \(C^2\)-close metrics, excluding any regular real eikonal \(B'+B^2+\mathcal R=0\) carrying the required stress.

We therefore work directly on phase space. Pick a smooth nonnegative bump \(\varphi\) compactly supported in \((0,\infty)\) with \(\int r^3\varphi(r)\,dr=1\), and replace the initial distribution by \(I(x,\omega)\varphi(r)\). Because the coordinate-time Hamiltonian \(-p_0(t,x,p_i)\) is homogeneous of degree one in \(p_i\) and preserves \(dx\,d^3p_i\), pushing forward this annular distribution reproduces every component of \(S_{ab}\) even through foci, while keeping frequencies bounded above and below on any compact causal tube. Including \(8\pi\) and splitting mass evenly between opposite null covectors \(\pm\zeta\) defines the reversal-even scalar measure \(dM_x(\zeta)\), and assigning equal power to both gravitational polarizations sets
\begin{equation}
 dF_x=\tfrac12\Pi\,dM_x,
 \label{pol_law}
\end{equation}
whose spatial representative~\eqref{projectors} is preserved by parallel transport on the null screen quotient (Supplement, Part~II, Sec.~G2).

\paragraph{Closed-slice finite-time input.}
We import the closed-slice finite-time vacuum wave theorem of OpenAI \emph{Vacuum gravitational collapse III}~\cite{CollapseIII} (Theorem~A, pp.~1--2), which handles projected caustics on compact boundaryless oriented slices. Specifically, for a regular conformal metric \(b\), scale \(\Omega\), and physical metric \(\widehat b=\Omega^{-2}b\), Ref.~\cite{CollapseIII} provides: (i) smooth vacuum data preparation removing a compactly supported annular polarization law on a connected relatively compact spatial domain \(D\) (with a vacuum boundary margin) or on a whole closed slice (Proposition~35.1 and Proposition~35.4, Sec.~35, pp.~264--273, lifting the physical preparation in either time orientation); (ii) exact evolution of vacuum waves at dyadic scale \(h=1/N\) with \(\|b_h-b\|_\infty+\|\Omega_h-\Omega\|_{C^1}\le C_{\rm slab}h\sqrt{1+\log N}\) (Theorems~32.1 and 32.4, pp.~218--228), permitting an auxiliary smooth retained stress \(X\) satisfying
\begin{equation}
 \Div_b X+\Omega^{-1}d\Omega\,\tr_b X=0
 \label{aux_cons}
\end{equation}
whose forward cones at some speed \(2\eta_0\in(0,1)\) stay in \(\{|\Omega|>c\}\) and disjoint from the designated vacuum region (Assumption~32.2 and Sec.~32.2, pp.~218--228); and (iii) derivative readings and short-line sliding averages converging to centered Gaussian moments with probability tending to one as \(N\to\infty\) (Lemma~34.12, pp.~262--263; Lemma~36.1 and Proposition~36.2, pp.~274--275).

\paragraph{Vacuum collars for noncompact ends.}
When \(\Sigma\) is noncompact, the gas may extend to every spatial end, so no vacuum margin separates a compact domain from infinity. Write \(\mathcal H(\gamma,K)=(R_\gamma+(\tr K)^2-|K|_\gamma^2,\,\Div_\gamma K-d\tr K)\) for the constraint operator and \(\mathcal N(S)=(2S_{\nu\nu},-S_{\nu i})\) for the normal matter source. On any relatively compact smooth collar \(U\) of a compact two-sided hypersurface in the initial slice, we clear the gas on an arbitrarily thin open subcollar of width \(\epsilon\) while preserving exact constraints and leaving data unchanged off \(U\), with metric and second-form increments obeying
\begin{equation}
 \|y\|_{W^{2,p}}+\|k\|_{W^{1,p}}\le C_{U,p}\epsilon^{1/p}\qquad(3<p<\infty)
 \label{collar_est}
\end{equation}
(Collar Lemma, Supplement, Part~II, Sec.~G3). On any component with nonzero gas, pick a ball \(V\Subset U\) off the central surface where \(I>0\) on an open directional patch, identify covector spheres via the square-root isometry, and modulate \(I\) over \(V\) by \((1+\sum_b e_b\psi_b)^2\) around four affinely independent null directions~\cite{CollapseIII} (Lemma~35.2, pp.~265--267). Because the null-square source columns \((2,\omega)\) span all four constraint components, this removes Killing and other finite-dimensional obstructions. Combining these modulations with support-preserving constraint recovery on curves~\cite{IMOT} (Theorems~1.1, 1.2, and 1.14(6)) produces a supported right inverse \(B:L^2\to H^2\times H^1\times\mathbb R^q\) for the uncut linearized system. Introducing a cutoff \(\chi_\epsilon\) supported within distance \(\epsilon\) of the central surface (disjoint from \(V\)), the resulting fixed-point equation contracts on an \(L^2\) ball of radius \(O(\sqrt\epsilon)\) without differentiating \(\chi_\epsilon\); conjugating by smooth local flows yields smoothness across \(\partial U\), and Calder\'on--Zygmund \(L^p\) boundedness yields Eq.~\eqref{collar_est}.

Exhausting a noncompact connected \(\Sigma\) by nested smooth compact domains and opening disjoint thin vacuum collars about their boundaries splits \(\Sigma\) into a central domain \(D\) and relatively compact outer pieces separated by open vacuum gaps [Fig.~\ref{global_fig}]. Applying Proposition~35.1 of Ref.~\cite{CollapseIII} independently on each outer piece yields smooth exact vacuum data on all of \(\Sigma\setminus\overline D\) without requiring any common frequency or collar thickness at infinity.

\paragraph{Protected causal past, auxiliary closure, and onto marking.}
Fix nested compact observation sets \(K_*\subset K^+\) and \(a<\inf t(K^+)\). By global hyperbolicity, the truncated past \(\mathcal P=J_g^-(K^+)\cap\{t\ge a\}\) is compact, with room for slightly widened past cones [Fig.~\ref{global_fig}]. Place the first collar outside a cylinder enclosing this enlarged past so that the central domain \(D\) contains all required feet with a vacuum margin, and double a slightly larger compact domain to form a closed three-manifold \(Y\) (taking \(D=Y=\Sigma\) when \(\Sigma\) is already closed). Construct a smooth background \(b_0\) on \([a,b_*]\times Y\) matching \(g\) on the protected past and solving the local coupled Einstein--Vlasov equations near \(\{a\}\times\overline D\) in wave-map gauge, remove the shift by the normal flow from \(a\), transport the extended gas across the closed slab, and set
\begin{equation}
 X=\Ein(b_0)-S_{\rm gas}
 \label{aux_stress}
\end{equation}
in physical scale \(\Omega=1\). By Bianchi and gas conservation, \(X\) obeys Eq.~\eqref{aux_cons}; moreover \(X\) vanishes near the preparation domain and on a neighborhood of the protected past, giving the speed margin of Assumption~32.2 of Ref.~\cite{CollapseIII} by compactness (Supplement, Part~II, Sec.~G4.2). Applying Propositions~35.1, 35.4 and Theorems~32.1, 32.4 of Ref.~\cite{CollapseIII} on \([a,b_*]\times Y\) yields exact vacuum metrics \(\widehat b_h\) on the protected region with \(\|\widehat b_h-b_0\|_\infty\le C'_{\rm slab}h\sqrt{1+|\log h|}\).

The chronological past in \(\widehat b_h\) of a slightly later open thickening of \(K_*\), truncated at \(a\) and adjoined to a short tapered reverse vacuum collar of its open footprint at \(a\), is a vacuum globally hyperbolic region in which that footprint is Cauchy. By the restriction property of maximal developments~\cite{Low} (Theorem~2.1 and Corollary~2.2, p.~2), this vacuum region embeds with its initial marking into the maximal globally hyperbolic vacuum development \((V_h,\widehat g_h)\) of the \emph{whole} vacuum initial data on \(\Sigma\) (joining \(D\) to the outer vacuum pieces, not the auxiliary cap). Extending the pushforward of \(\partial_t\) from the vertical segments above the footprint to a complete future timelike field \(Z_h\) on \(V_h\) defines an onto diffeomorphism
\begin{equation}
 \Phi_h(t,x)=\operatorname{Fl}^{t-a}_{Z_h}(\iota_h(x)),
 \label{marking}
\end{equation}
which coincides with the original comparison coordinates on a neighborhood of \(K_*\) [Fig.~\ref{global_fig}] (Supplement, Part~II, Sec.~G4.3).

\paragraph{Observer energy, diagonal selection, and weak products.}
Although \(C'_{\rm slab}\) can grow as the observation set expands and \(a\) recedes, the limiting derivative moments depend only on the fixed observer \(\nu\). In a fixed orthogonal chart on the protected region, Lemma~34.12 and Eqs.~(32.6)--(32.9), (32.14), (36.1) of Ref.~\cite{CollapseIII} give leading first-derivative increment \(i\zeta_m v_{ab}\) with covariance
\begin{equation}
 4\int\zeta_m\zeta_n\,dF_{x,ab,cd}=2\int\zeta_m\zeta_n\Pi_{ab,cd}\,dM_x(\zeta),
 \label{cov_id}
\end{equation}
whose trace \(g^{ac}g^{bd}\Pi_{ab,cd}=2\) yields Eq.~\eqref{trace_id} (nullity, transversality, and vanishing trace eliminate the remaining contractions in Eq.~(17) of Ref.~\cite{Burnett}). In the normal orthonormal frame, every individual derivative row has variance bounded by
\begin{equation}
 4\int|\zeta_m|^2\,d\tr F_x\le 4S(\nu,\nu),
 \label{energy_bound}
\end{equation}
independent of the remote preparation slice, radial frequency profile, and exterior data.

Cover \(M\) by countably many triples of nested precompact coordinate boxes and exhaust \(M\) by compacts \(K_j\) containing the first \(j\) outer boxes. At stage \(j\), apply Proposition~36.2 of Ref.~\cite{CollapseIII} on the first \(j\) boxes to sliding line averages \(A_j\) of length \(d_j=h_j^{1-\delta}\) for first rows, all quadratic pairs, and individual even powers through \(2j\). Select one dyadic \(h_j<1/j\) and one realization making the metric error on \(K_j\), \(d_j\), and all listed average errors smaller than \(1/j\), and pull back \((V_{h_j},\widehat g_{h_j})\) by Eq.~\eqref{marking}. Integrating the nonnegative even-power averages over outer boxes bounds the \(L^{2m}\) norms on middle boxes via Fubini and Eq.~\eqref{energy_bound} uniformly in \(j\) once \(j\ge m\). Testing any row or pair \(H_j\) against a smooth compactly supported density \(\phi\) via \(\langle H_j,\phi\rangle=\langle A_j H_j,\phi\rangle+\langle H_j,(1-A_j^*)\phi\rangle\) with \(\|(1-A_j^*)\phi\|_2\le d_j\|\partial_{\rm line}\phi\|_2\) yields Eq.~\eqref{global_limits} for all \(1\le p<\infty\) and all quadratic products (Supplement, Part~II, Sec.~G5).

Two technical extensions complete Theorem~\ref{global_result} (Supplement, Part~II, Sec.~G6). First, if \(I\) is only locally \(C^{12}\), additive smooth angular bumps in the Collar Lemma and positive smoothing of \(I\) in \(C^{10}\) (with an \(H^8\) constraint correction and coupled wave-map/Vlasov evolution) approximate the target before selecting \(h_j\). Second, when \(\Sigma\) is nonorientable, its doubled closed manifold \(Y\) satisfies \(TY\simeq o^{\oplus 3}\) for the orientation line \(o\)~\cite{HH} (Lemma~1.3); replacing the trivial frame bundle by the reflection-equivariant internal Lorentz bundle \(\mathbb R\oplus o^{\oplus 3}\) with scalar principal elliptic weights~\cite{CollapseIII} (Sec.~33.1 and pp.~219--224) extends the estimates of Ref.~\cite{CollapseIII} through Proposition~36.2 directly on \(Y\).

\section{Geodesically complete approximants in the conformal subclass}\label{sec:complete}

Theorem~\ref{complete_result} controls both temporal ends of the vacuum developments themselves under the additional hypotheses of a Cauchy surface \(\Gamma\simeq\mathbb R^3\) carrying spatially compact gas, an exact static Schwarzschild exterior, and regular future and past conformal ends in the sense of OpenAI \emph{Vacuum gravitational collapse I}~\cite{CollapseI} (Secs.~Zc3.1, Zc3.3). Full details are given in Supplement, Part~II, Sec.~GE.

In each time orientation, bending the exterior of \(\Gamma\) in the exact static region (where \(R^2\widehat b=-R^2 A\,du^2+2\,du\,dR+q_{S^2}\) with \(R=1/r\), \(A=1-2m/r\), \(u=T-r_*\)) via a rounded convex graph \(T=\max(0,r_*+\epsilon R-B)\) yields a spacelike disk meeting null infinity transversely~\cite{CollapseI} (p.~95). This disk forms the bottom of a compact regular conformal evolution bounded above by an embedded past null cone of a timelike-infinity vertex where \(\Omega=d\Omega=0\) and \(\nabla_b^2\Omega=-sb\) (\(s>0\)).

\paragraph{Plateau deformation keeping the same marking.}
The orthogonal splitting \(M=\mathbb R\times\Sigma\) and observer \(\nu\) in Eq.~\eqref{projectors} are fixed independently of \(\Gamma\). Writing \(\Gamma=\{t=\gamma(x)\}\), choose a connected compact \(K\) enclosing the enlarged observations and the gas support on \(\Gamma\), and pick \(a\) strictly below \(K\) and \(J^-(K)\cap J^+(\Gamma)\). Let \(A\) be a connected compact smooth domain on \(\{t=a\}\) strictly below \(\Gamma\) containing the footprint \(J^-(K)\cap\{t=a\}\) with a margin, and let \(t=f(x)\) be the lower boundary of \(J^+(A)\cup J^+(\Gamma)\). Tilting by \(f_\delta=f-\delta\rho e^{Cf}\) (for large \(C\), small \(\delta>0\), and a compact cutoff \(\rho\)) creates a strict spacelike margin that survives local convolution~\cite{CollapseI} (Sec.~Rg2.2), yielding a smooth Cauchy graph \(\Gamma'\) agreeing with \(\Gamma\) outside a compact set and carrying a constant-time plateau \(t=a'\) containing all observation feet and gas trajectories. Pushing the static bends past this compact change preserves both regular conformal ends~\cite{CollapseI} (Sec.~Zc3.1, p.~93) (Supplement, Part~II, Sec.~GE.2).

\paragraph{Three coupled evolutions from one preparation.}
At each stage we evolve three closed slabs from a single physical vacuum preparation on a domain \(D\) strictly inside the plateau: the physical observation slab of Sec.~\ref{sec:global} (giving the fixed-observer comparison) together with future and past regular conformal slabs. To close each conformal slab, continue the static exterior through \(R=0\) into negative scale and add a compact cap with auxiliary scalar fields supplying the constraint discrepancy, raising the null top to a spacelike cap kept short enough that the future of the cap stress stays disjoint from all scale zeros and the physical region~\cite{CollapseI} (Lemma~12.3, Secs.~Rg2.1--Rg2.2, pp.~152--154; Sec.~Zc3.2, p.~94). Only the total auxiliary cap stress
\begin{equation}
 X=\Omega^{-2}\Ein(\widehat b)-S_{\rm gas}
 \label{cap_stress}
\end{equation}
enters Ref.~\cite{CollapseIII} (p.~220 and Assumption~32.2), where it satisfies Eq.~\eqref{aux_cons}. Solving Eqs.~(35.6)--(35.7) of Ref.~\cite{CollapseIII} once on \(D\), inserting the same physical increment into \(\Gamma'\) and all three slabs (with Proposition~35.4 of Ref.~\cite{CollapseIII} reversing orientation in the past slab), and transferring via bounded order-zero elliptic operators across the three extensions~\cite{CollapseIII} (Eqs.~(35.2)--(35.3), (32.13), and Corollary~35.5) allows Theorem~32.4 of Ref.~\cite{CollapseIII} to run all three evolutions with \emph{one} common Gaussian input (Supplement, Part~II, Sec.~GE.3).

\paragraph{Recovering the vertices and geodesic completeness.}
In the conformal splitting \(I=(\Omega,n,s)\) of Ref.~\cite{CollapseIII} (Eqs.~(32.1)--(32.5)), parallelism gives \(dI=-UI\) and \(2\Omega s+n\cdot n=0\). By the regular estimates of Ref.~\cite{CollapseIII} (Eq.~(32.14)), \(I_h\to I\) in \(C^1\). Since \(n=0\), \(s\ne0\), and \(dn=-se\) is invertible at each reference vertex, \(n_h\) provides local coordinates near the vertex in which \(\{\Omega_h=0\}\) is an exact standard double cone; continuing the generators to the unchanged disk edge recovers the regular null cone of each end~\cite{CollapseI} (proof of Proposition~12.4, pp.~154--155). Reattaching the exact static Schwarzschild wedges~\cite{CollapseI} (Sec.~Zc2.6) and matching future and past Cauchy developments across \(\Gamma'\) yields the maximal globally hyperbolic vacuum development, which is timelike and null geodesically complete in both directions by Lemma~11.4 of Ref.~\cite{CollapseI}.

For a unit-speed spacelike geodesic \(\widehat b(v,v)=1\), the rescaled velocities \(Y=v/\Omega\) and \(Z=v/\Omega^2\) obey
\begin{equation}
 \nabla^b_v Y=d\Omega(Y)Y-\grad_b\Omega,\qquad
 \nabla^b_v Z=-\Omega^{-1}\grad_b\Omega
 \label{spacelike_ode}
\end{equation}
with \(b(Y,Y)=1\) and \(x'=\Omega Y\). Any finite maximal affine endpoint forces \(|Y|\to\infty\) on late visits to either closed conformal box (otherwise Eq.~\eqref{spacelike_ode} extends the geodesic smoothly at positive scale). At large \(|Y|\), \(Y\) is nearly null, so a temporal function \(\tau\) constant on the bottom of the box is strictly monotone along late visits, forcing \(\int|v|\,d\lambda<\infty\) for a tail inside a box. Equation~\eqref{spacelike_ode} and \(1/\Omega=|Z|/|Y|\) then give \(|(\log|Z|)'|\le C(|v|+1/|Y|)\), bounding \(Z\) and contradicting \(|Y|\to\infty\). Repeated visits between boxes are excluded by inward crossing, and exact energy conservation \(E=A\dot T\) with \(A^{-1}\dot r^2+r^2|\dot\omega|^2=1+E^2/A\) excludes finite-affine escape in the static exterior (Supplement, Part~II, Sec.~GE.4). Using the graph marking \(\Phi_h(t,x)=\operatorname{Fl}^{t-a(x)}_{Z_h}(\iota_h(x))\) from the physical observation slab keeps every derivative test inside one time gauge while preserving affine completeness.

\paragraph{Small-data class and explicit anisotropic-pressure gas.}
Starting from the Minkowski conformal boxes, the regular-vertex stability theorem for the Einstein--Vlasov system in Ref.~\cite{CollapseI} (Sec.~Zc2.5, Lemma~11.2, and Sec.~Zc2.6) implies that the hypotheses of Theorem~\ref{complete_result} hold for all sufficiently small smooth constrained data near Minkowski space with fixed gas support, static Schwarzschild matching radius, and compact momentum annulus, with no interior symmetry required (the smallness is imposed on the smooth gas data before adding oscillations).

Concretely, take time-symmetric data \(K=0\), \(\gamma=\phi^4\delta\), radial physical energy density \(\rho(x)=\varepsilon b_*(|x|)\) supported in a fixed spatial annulus, and in the \(\gamma\)-orthonormal frame set
\begin{equation}
 I(x,\omega)=\frac{\rho(x)}{4\pi}\big(1+Q_{ij}(x)\omega_i\omega_j\big),
 \label{aniso_example}
\end{equation}
where \(Q=Q^t\) is smooth, trace free, nonzero somewhere in the gas, and obeys \(\|Q\|_{\rm op}<\frac12\), multiplied by a normalized radial momentum bump. Evenness in \(\omega\) sets the momentum density to zero, while the spatial pressure is genuinely anisotropic:
\begin{equation}
 T_{ij}=\rho\big(\tfrac13\delta_{ij}+\tfrac{2}{15}Q_{ij}\big).
 \label{aniso_pressure}
\end{equation}
For small \(\varepsilon>0\), the Hamiltonian constraint \(\Delta\phi=-2\pi\rho\phi^5\) solves uniquely via its Newton integral contraction to a smooth positive radial factor with exact isotropic Schwarzschild exterior \(\phi=1+m/(2r)\), \(m=\int\rho\phi^5\,dx>0\), approaching Minkowski data smoothly as \(\varepsilon\downarrow0\) (Supplement, Part~II, Sec.~GE.5). Fixing any sufficiently small \(\varepsilon>0\) yields a single sequence of geodesically complete vacuum spacetimes realizing this nonzero anisotropic massless gas throughout its entire evolution.

Two boundaries of the global framework remain open: arbitrary smooth non-globally-hyperbolic domains (such as the static metric~\eqref{caustic_metric} with periodically identified \(t\), whose timelike circles preclude Cauchy embedding), and geodesic completeness under general asymptotic decay alone (Problem~8.5 of Ref.~\cite{Survey}) without an exact static exterior and regular conformal ends.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25895610/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25895610}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}
\section*{End Matter}
\appendix
\setcounter{secnumdepth}{1}
\section{The Ricci symbol at a null harmonic}\label{modes}

For a covector \(k\) let \(P_k h=h(k^\sharp,\cdot)-k\tr_b h/2\) and \(k\odot z=k\otimes z+z\otimes k\). The two-fast-derivative symbol is
\begin{equation}
 \mathcal A_k h=\tfrac12[b^{-1}(k,k)h-k\odot P_k h].
\end{equation}
If all lower Ricci coefficients vanish, fast differentiation in the contracted Bianchi identity puts every nonzero mode of the next coefficient in \(\ker P_{k_\nu}\). At non-null \(k\), \(2/b^{-1}(k,k)\) inverts the symbol on this space. For null \(k\ne0\), use a null pair \(L=k^\sharp,\underline L\) with \(b(L,\underline L)=-1\) and orthonormal screen vectors \(e_i\). The components of \(P_k h\) on \(L,e_i,\underline L\) are \(h_{LL},h_{Li},\tr_S h/2\), so \(P_k\) is onto. Thus \(\mathcal A_k\) reaches precisely those members of \(\ker P_k\) with vanishing trace-free screen part.

Order \(-1\) vanishes by transversality and trace. At order zero, Eq.~\eqref{power} removes the screen fundamental. The frozen metric \(-2\,dv\,dw+M_{ij}(v)dy^i dy^j\) has only
\begin{equation}
 R_{vv}=-\tfrac12\tr(M^{-1}M'')+\tfrac14\tr[(M^{-1}M')^2],
\end{equation}
with derivatives in \(v\). Taking \(M=I+\lambda D\cos(v/\lambda)\) gives Eq.~\eqref{mean}. For ray \(A\), the Ricci coefficient of \(\cos 2\theta_A\) before adding \(p\) is \(-3|D_A|_b^2 k_A^{\otimes 2}/8\). Let \(s_A\) be the screen metric extended by zero on the null pair. Since \(P_{2k_A}s_A=-2k_A\),
\begin{equation}
 \mathcal A_{2k_A}\!\left(\tfrac{3}{32}|D_A|_b^2 s_A\right)
 =\tfrac{3}{8}|D_A|_b^2 k_A^{\otimes 2} .
\end{equation}
Thus a pure screen trace in \(p\) cancels the longitudinal second harmonic in Ricci. Solve the symbol equations for the remaining sine fundamentals and mixed cosines.

At order one a single fast derivative on a self pair gives a sine times a cosine. The two-fast pairing of \(a\) with the sine fundamental of \(p\) is also odd. No triple of signed unit indices sums to zero. Thus the mean vanishes. The pure third harmonic has zero screen part by the same plane formula, now allowing a second harmonic in \(M\). Add \(U_A\sin\theta_A+V_A\cos 2\theta_A\) to \(p\), with trace-free screen tensors in a parallel frame. Their only effect on pure screen sources is through the one-fast-derivative linearization. With \(\mathcal T_A=2\nabla_{L_A}+\Box_b v_A\), the contributions are \(-\mathcal T_A U_A\cos\theta_A/2\) and \(\mathcal T_A V_A\sin 2\theta_A\). Linear transport cancels the two known coefficients. The symbol now solves for \(c\) in Eq.~\eqref{profile}. See Supplement, Part~I, Sec.~5, for the mode count.

\section{Two constraint corrections and the gauge}\label{data}

For future unit normal \(n\), write \(K=-\Lie_n\gamma/2\), \(\tau=\tr_\gamma K\) and \(A_0=K-\tau\gamma/3\). With \(\mathcal D X\) the trace-free part of \(\Lie_X\gamma\), take~\cite{BI,Data}
\begin{equation}
 \widehat\gamma=\phi^4\gamma,\qquad
 \widehat K=\phi^{-2}(A_0+\mathcal D X)+\tau\widehat\gamma/3 .
\end{equation}
Prescribe \((\phi,X)=(1,0)\) on the boundary. For streams multiply the sampled density by \(\phi^{-4}\); the energy and covariant momentum then scale as \(\phi^{-8}\) and \(\phi^{-6}\). At the limiting moments the original data solve the constraints. The linearized elliptic system is invertible on a small ball by coercivity, giving the first correction by the implicit function theorem.

For the vacuum correction the data oscillate. The Hamiltonian residual gives \(R_\gamma=|K|^2-\tau^2+O_N(\lambda^2)\). Equation~\eqref{four} makes \(\|R_\gamma\|_{3/2}+\|K\|_3+\|D\gamma\|_3\) small. In the linearized momentum equation integrate \(y\,d\tau\), \(y=\phi-1\), by parts. With zero boundary data \(\|y\|_6\lesssim\|Dy\|_2\), so the coupling is small relative to the principal energy. Trace-free spatial polarization also gives \(\tau=\tau_b+O_N(\lambda)\) in scaled norms. Rescaled Dirichlet regularity~\cite{ADN} and the product bound \(|fg|_s\lesssim\lambda^{-3/2}|f|_s|g|_s\) give a contraction for increments of size \(C_N\lambda^2\) (Supplement, Part~I, Sec.~6). The corrected pair satisfies
\begin{equation}
 \|\Delta\gamma\|_2+|D\Delta\gamma|_s+|\Delta K|_s\le C_N\lambda^2 .
\end{equation}

Keep the lapse and shift. Once the spatial metric time derivative is set by \(\widehat K\), the four remaining time derivatives enter the lowered gauge conditions with diagonal coefficients \(G^{00}/2,G^{00},G^{00},G^{00}\). Set \(Z_g=H(G)-h^\psi=0\) initially. The normal projections of the trace reversal of \(\Lie_{Z_g}G/2\) reduce to \(\nabla_n(Z_g)_\alpha/2\), since tangential derivatives vanish. The constraints set these to zero. Contracted Bianchi gives
\begin{equation}
 \nabla^\mu\nabla_\mu (Z_g)_\alpha+\Ric(G)_{\alpha\beta}Z_g^\beta=0.
\end{equation}
The same argument applies to Eq.~\eqref{reduced} at the limit of the iteration: each stream is trace free and conserved on the common metric \(b_N\).

\section{The gain on a spatial wavefront}\label{gain}

For one ray write \(X\psi=f_A=J_\lambda W_A/(2L^0)\). In the commutator of \(Q\) and \(X\), the principal tensor is \(2\nabla^i X^j\). Raising both indices of \(\nabla^2 v\) leaves only screen pairs and terms with an \(L\) index. Since
\begin{equation}
 \tr_S\nabla^2\psi=Q\psi+2\nabla^2\psi(L,\underline L),
\end{equation}
the surface estimate and transport give \(|[Q,X]\psi|_s\le C_NE\). Moreover \(\lambda\|\partial^2 w\|_2\le C_N(E+\lambda\|Z\|_2)\) by solving for \(w_{tt}\). For a smooth background coefficient \(d\), commuting \(d\) past \(J_\lambda\) gives a kernel containing \(d(x)-d(y)\). Each scaled derivative either preserves this difference or supplies a factor of \(\lambda\). Hence
\begin{equation}
 |[d,J_\lambda]z|_s\le C_N\lambda\|z\|_2 .
\end{equation}
This pays for the second derivatives in \([Q,J_\lambda]W_A\). In \(QW_A\), derivatives on the fixed ray fields leave at most one derivative of \(w\), and \(Qw\) differs from \(Z\) by first derivatives and an \(O_N(\lambda)\) multiple of second derivatives. Thus \(|Q f_A|_s\le C_N(E+\|Z\|_2)\), closing transport of \(Q\psi\).

For a screen component \(a\) of \(\nabla_S\psi\), each \((\lambda D)^I a\), \(|I|\le s\), now has one tangential derivative in \(L^2\) bounded by \(C_N E\). Apply \(H^1\subset L^8\) on each surface patch and integrate transversely in \(L^2\). On a ball of radius \(2\lambda\) this gives
\begin{equation}
 \sup_y\|a(y+\lambda\,\cdot)\|_{H^s(B_2)}\le C_N\lambda^{-3/4}E .
\end{equation}
The left side controls multiplication in \(|\cdot|_s\) by rescaling on a bounded-overlap cover. For \(L\psi=J_\lambda W_A/2\) the corresponding bound is \(C_N\lambda^{-1/2}E\) by spatial \(H^1\subset L^6\) and one scaled derivative. Applying these bounds to Eq.~\eqref{null} gives the gain in Eq.~\eqref{bound}.


\begin{thebibliography}{99}
\rightskip=0pt plus 1.7em\relax
\bibitem{Isaacson1} R.~A. Isaacson, Gravitational radiation in the limit of high frequency. I. The linear approximation and geometrical optics, \href{https://doi.org/10.1103/PhysRev.166.1263}{Phys. Rev. \textbf{166}, 1263 (1968)}.
\bibitem{Isaacson2} R.~A. Isaacson, Gravitational radiation in the limit of high frequency. II. Nonlinear terms and the effective stress tensor, \href{https://doi.org/10.1103/PhysRev.166.1272}{Phys. Rev. \textbf{166}, 1272 (1968)}.
\bibitem{Burnett} G.~A. Burnett, The high-frequency limit in general relativity, \href{https://doi.org/10.1063/1.528594}{J. Math. Phys. \textbf{30}, 90 (1989)}.
\bibitem{Survey} C. Huneau and J. Luk, High-frequency solutions to the Einstein equations, \href{https://doi.org/10.1088/1361-6382/ad5487}{Class. Quantum Grav. \textbf{41}, 143002 (2024)}, \href{https://arxiv.org/abs/2404.07659v1}{arXiv:2404.07659v1}.
\bibitem{Forward} C. Huneau and J. Luk, Burnett's conjecture in generalized wave coordinates, \href{https://arxiv.org/abs/2403.03470v1}{arXiv:2403.03470v1} (2024).
\bibitem{Double} J. Luk and I. Rodnianski, High-frequency limits and null dust shell solutions in general relativity, \href{https://arxiv.org/abs/2009.08968v1}{arXiv:2009.08968v1} (2020).
\bibitem{One} A. Touati, Geometric optics approximation for the Einstein vacuum equations, \href{https://doi.org/10.1007/s00220-023-04790-x}{Commun. Math. Phys. \textbf{402}, 3109 (2023)}, \href{https://arxiv.org/abs/2206.12318v4}{arXiv:2206.12318v4}.
\bibitem{Many} A. Touati, The reverse Burnett conjecture for null dusts, \href{https://doi.org/10.1007/s40818-025-00213-3}{Ann. PDE \textbf{11}, 22 (2025)}, \href{https://arxiv.org/abs/2402.17530v2}{arXiv:2402.17530v2}.
\bibitem{Polar} C. Huneau and J. Luk, High-frequency backreaction for the Einstein equations under polarized $U(1)$-symmetry, \href{https://doi.org/10.1215/00127094-2018-0035}{Duke Math. J. \textbf{167}, 3315 (2018)}, \href{https://arxiv.org/abs/1706.09501v1}{arXiv:1706.09501v1}.
\bibitem{Dust} C. Huneau and J. Luk, High-frequency backreaction for the Einstein equations under $U(1)$ symmetry: From Einstein--dust to Einstein--Vlasov, \href{https://arxiv.org/abs/2506.21779v1}{arXiv:2506.21779v1} (2025).
\bibitem{Wen130} J. Wen, Local Vacuum Realization of Smooth Massless Einstein--Vlasov Metrics, Zenodo v1.3.0 (31 December 2026), \href{https://doi.org/10.5281/zenodo.25820430}{DOI 10.5281/zenodo.25820430}.
\bibitem{CollapseIII} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Vacuum-gravitational-collapse-III-Vacuum-waves-and-the-focusing-of-light-December-30-2026/paper.pdf}{Vacuum gravitational collapse III: Vacuum waves and the focusing of light}, preprint (30 December 2026 edition).
\bibitem{Kinetic} H. Andr\'easson, The Einstein--Vlasov system/kinetic theory, \href{https://doi.org/10.12942/lrr-2011-4}{Living Rev. Relativ. \textbf{14}, 4 (2011)}.
\bibitem{BS} A.~N. Bernal and M. S\'anchez, Further results on the smoothability of Cauchy hypersurfaces and Cauchy time functions, \href{https://arxiv.org/abs/gr-qc/0512095v1}{arXiv:gr-qc/0512095v1}.
\bibitem{CollapseI} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Vacuum-gravitational-collapse-I-Failure-of-weak-and-strong-cosmic-censorship-in-vacuum-December-30-2026/paper.pdf}{Vacuum gravitational collapse I: Failure of weak and strong cosmic censorship in vacuum}, preprint (30 December 2026 edition).
\bibitem{IMOT} P. Isett, Y. Mao, S.-J. Oh, and Z. Tao, Integral formulas for under/overdetermined differential operators via recovery on curves and the finite-dimensional cokernel condition I: General theory, \href{https://arxiv.org/abs/2509.04617v1}{arXiv:2509.04617v1}.
\bibitem{BI} R. Bartnik and J. Isenberg, The constraint equations, \href{https://doi.org/10.1007/978-3-0348-7953-8_1}{in \emph{The Einstein Equations and the Large Scale Behavior of Gravitational Fields} (Birkh\"auser, Basel, 2004), pp.~1--38}.
\bibitem{Sachs} R. Sachs, Gravitational waves in general relativity. VI. The outgoing radiation condition, \href{https://doi.org/10.1098/rspa.1961.0202}{Proc. R. Soc. London A \textbf{264}, 309 (1961)}.
\bibitem{Ell} C. Huneau and J. Luk, Einstein equations under polarized $U(1)$ symmetry in an elliptic gauge, \href{https://doi.org/10.1007/s00220-018-3167-z}{Commun. Math. Phys. \textbf{361}, 873 (2018)}, \href{https://arxiv.org/abs/1706.09499v1}{arXiv:1706.09499v1}.
\bibitem{HKM} T.~J.~R. Hughes, T. Kato, and J.~E. Marsden, Well-posed quasi-linear second-order hyperbolic systems with applications to nonlinear elastodynamics and general relativity, \href{https://doi.org/10.1007/BF00251584}{Arch. Ration. Mech. Anal. \textbf{63}, 273 (1977)}.
\bibitem{Low} R.~J. Low, Speed limits in general relativity, \href{https://arxiv.org/abs/gr-qc/9812067v1}{arXiv:gr-qc/9812067v1}.
\bibitem{HH} J. Hass and J. Hughes, \href{https://cs.brown.edu/people/jhughes/papers/Hass-IOS-1985/paper.pdf}{Immersions of surfaces in 3-manifolds}, Topology \textbf{24} (1985).
\bibitem{TorchbearerWen2026} J. Wen, M. Liu, and C.-K. Duan, Autonomous theoretical research with persistent memory and blinded verification, Zenodo v1.1.0 (2026), \href{https://doi.org/10.5281/zenodo.25660333}{DOI 10.5281/zenodo.25660333}.
\bibitem{Data} A. Touati, High-frequency solutions to the constraint equations, \href{https://doi.org/10.1007/s00220-023-04715-8}{Commun. Math. Phys. \textbf{402}, 97 (2023)}, \href{https://arxiv.org/abs/2206.13062v2}{arXiv:2206.13062v2}.
\bibitem{ADN} S. Agmon, A. Douglis, and L. Nirenberg, Estimates near the boundary for solutions of elliptic partial differential equations satisfying general boundary conditions II, \href{https://doi.org/10.1002/cpa.3160170104}{Commun. Pure Appl. Math. \textbf{17}, 35 (1964)}.
\end{thebibliography}
\end{document}